\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\DeclareUnicodeCharacter{00B3}{\texorpdfstring{\textsuperscript{3}}{\textthreesuperior}}
\pdftrailerid{}
\hypersetup{pdfauthor={Peter Graham},
  pdftitle={Minimal homeomorphisms of R³ and punctured R³: Ulam's Scottish Book Problem 115 in dimension three}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\title{Minimal homeomorphisms of R³ and punctured R³: Ulam's Scottish Book Problem 115 in dimension three}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 28, 2026}

\begin{document}
\maketitle

\begin{abstract}
In the Scottish Book (1935--1941) Stanisław Ulam asked whether a
homeomorphism of Euclidean space can have a dense orbit from every
point but one. He did not specify whether to iterate only forward or
in both directions. For forward orbits the answer is no, as John Oxtoby
noted. We construct homeomorphisms of three-space and of three-space
minus a point with every full orbit (in both directions) dense, settling
the three-dimensional case of both questions John Franks listed as open
in 2015. The second map extends to fix the missing point, the only point
whose full orbit is then not dense. Our proof, formalized in Lean,
adapts Anosov and Katok's approximation by conjugation and Fathi and
Herman's circle action construction to fix one or two points on the
three-sphere, viewed as three-space with a point at infinity.

This work has not yet been reviewed by experts.
The proof, Lean formalization and text were produced by AI models from
OpenAI and Anthropic, working under the author's direction.
\end{abstract}
\medskip

\section{Introduction}

In Problem 115 of the Scottish Book \cite[p.~33]{ulam}, Ulam asks two
questions. Can a homeomorphism $h$ of $\R^d$ have a point $p$ for which
\textquotedblleft the sequence of points $h^n(p)$\textquotedblright{}
is dense? \textquotedblleft Can one even demand that all points except
one should have this property?\textquotedblright{} Ulam leaves the range of $n$ unspecified.

For a homeomorphism $f$ of $X$, the \emph{forward orbit} of $x$ is
$\{f^j(x):j\ge0\}$ and the \emph{full orbit} is $\{f^j(x):j\in\Z\}$.
We call $f$ \emph{minimal} if every full orbit is dense in $X$.

Ulam credits Besicovitch \cite{besicovitch} with one dense orbit for
$d=2$. Oxtoby \cite[p.~207]{book} answers yes to the first question
for $d\ge2$. For forward orbits, he writes, \textquotedblleft the
answer to the second question is always no.\textquotedblright{}
He cites Dowker \cite[Th.~K]{dowker} and, more generally, Homma and
Kinoshita \cite[Th.~5]{hk}.

Franks \cite[p.~208]{book} asks for a homeomorphism of $\R^d$ or
$\R^d\setminus\{0\}$ \textquotedblleft with the full orbit of every
point dense.\textquotedblright{} He listed both cases as open for
$d\ge3$ in 2015. As he notes, Gottschalk \cite[Theorem~B, p.~917]{gottschalk}
rules out dense forward orbits from every point of either space.
Such a map on a locally compact space forces compactness.

\begin{theorem}\label{thm:main}
Both $\R^3$ and $\R^3\setminus\{0\}$ admit minimal homeomorphisms.
\end{theorem}

\begin{theorem}\label{thm:extension}
There is a homeomorphism of $\R^3$ fixing $0$ whose restriction to
$\R^3\setminus\{0\}$ is minimal, or equivalently, under which the full
orbit of every nonzero point is dense in $\R^3$.
\end{theorem}

For $d=3$, Theorem~\ref{thm:main} answers both questions of Franks and
Theorem~\ref{thm:extension} answers Ulam's second question for full
orbits. We slow periodic maps on $S^3$ near chosen points so the limit
fixes them while every other full orbit is dense.

Brouwer's translation theorem \cite{brouwer} applied to $f^2$ rules
out the plane. Le Calvez and Yoccoz \cite{lcy} ruled out the finitely
punctured plane, and Franks \cite{franks} gave a Conley index proof.
Hernández-Corbato, Le Calvez and Ruiz del Portal
\cite[Corollary 1.4]{hcr} excluded orientation-reversing minimal
homeomorphisms of $\R^3$. We do not treat either space for $d\ge4$.

\section{Construction on the three-sphere}

\begin{lemma}\label{lem:sphere}
For any $p,q\in S^3$, possibly equal, there is a homeomorphism of $S^3$
fixing $p$ and $q$ with every other full orbit dense in $S^3$.
\end{lemma}

\begin{proof}[Proof of Theorems~\ref{thm:main} and~\ref{thm:extension} from Lemma~\ref{lem:sphere}]
Write $S^3=\R^3\cup\{\infty\}$ and take $p=\infty$.
Deleting $p$ gives the whole-space example for $q=p$ and the extension
for $q=0$. In the latter case delete $0$ too for the punctured example.
Deleting a fixed point leaves an invariant dense open set, in which
a full orbit is dense exactly when it is dense in the ambient space.
\end{proof}

We outline the construction for Lemma~\ref{lem:sphere} here and give
the full proof in Lean (Section~\ref{sec:lean}). The circle acts freely on the unit sphere
$S^3$ in $\mathbb C^2$ by scalar multiplication. Using Anosov and
Katok's approximation by conjugation \cite{ak}, Fathi and Herman
\cite[\S1.3, Theorem~1]{fh} obtained minimal diffeomorphisms on compact
connected manifolds with a smooth free circle action, as Katok announced
in 1972. Citing Stepanoff flows, they recall how changing time in a
minimal flow on a compact smooth manifold gives one after removing a
point. Pries \cite{pries} used this idea on punctured surfaces of
genus one and two. We change time on periodic maps.

Start with the identity and use conjugates of multiplication by roots
of unity. At scale $\varepsilon>0$, conjugate the action preserving
the current map $f$ so every orbit circle is $\varepsilon/8$-dense.
Fix a time bound $N$, then choose a rotation $T$ near $f$ of arbitrarily
large prime period $Q>8N+32$. From any start, times $0,\ldots,N$ in
either direction give an $\varepsilon/4$-dense set. For distinct marked
points $p,q$ at most one rotation takes $p$ to $q$ by freeness. Avoid
its order to separate their $T$-orbits.

Build disjoint tubes through these orbits, one tube if $p=q$.
In each, $T$ adds one to time $s$ modulo $Q$ at fixed disk coordinate.
At each mark $m$ we maintain a path to $f(m)$ whose translates by
$f^j$, $-2\le j\le1$, lie in $B(m,r)$ with $10r<\varepsilon$.
The four unit strips $|s|\le2$ follow these paths within $r$, giving
a closed set $S\subset B(p,2r)\cup B(q,2r)$.

To move the marks arbitrarily little, conjugate $T$ by a change of time,
slowing near $s=0$ and speeding up elsewhere to keep the period.
To control visits, compare all delay widths with one map $G$. Off $S$
the new map and its inverse agree with $G$ and its inverse. Outside the
tubes $G=T$. Inside, $G$ advances time at speed $v$ depending only on
the disk coordinate, with $1\le v\le4/3$ and $v-1\le8/(Q-8)$.

Through time $N$ the drift from $T$ is at most $8N/(Q-8)$ in tube time.
The strip $0\le s\le1$ follows the original path arbitrarily closely and
all others are its translates by the action. Uniform continuity of the
paths and action lets us make the spatial drift less than
$\varepsilon/4$ by taking $Q$ large and tubes thin. Thus $G$ visits every
ball of radius $\varepsilon/2$ in either direction.

From any point at least $\varepsilon$ from both marks, one direction
avoids $S$ through time $N$. In a tube take $2<|s|\le Q/2$ and move
away from zero. No return is possible since $Q/2+4N/3<Q-2$.
By continuity each segment stays off $S$ under small perturbations
of the starting point and steps. Compactness of the starting set gives
one tolerance $\rho>0$ for visits at scale $\varepsilon$ for all delay widths.

Now narrow the delay to obtain paths at radius $t<r/2$ with $12t<\rho$.
The map and its inverse change by less than $6r$, so all later changes
total at most $12t$. The uniform limits are inverse to one another and fix
$p,q$ since their displacements tend to zero. As $\varepsilon\to0$
every other point eventually qualifies at every scale, so its full
orbit is dense even if the direction varies.

\section{Formal verification}\label{sec:lean}

Lean proves Theorems~\ref{thm:main} and~\ref{thm:extension} and
Lemma~\ref{lem:sphere} as \texttt{scottish115}, \texttt{fixed\_origin}
and \texttt{sphere} in the namespace \texttt{Scottish115}. The proof uses
only the standard axioms \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. The models are Euclidean three-space over $\R$, the
same space with zero removed and the unit sphere in $\R^4$. The definition
\texttt{fullOrbit} includes the starting point and all forward and
backward iterates. In \texttt{fixed\_origin} the maps agree at every
nonzero point. The guide \texttt{lean/README.md} maps the outline to
the files in the accompanying code repository.

\noindent\url{https://github.com/6/clank-lab/tree/scottish-115-v1/results/scottish-115}


\begin{thebibliography}{99}
\bibitem{ak}
D.~V. Anosov and A.~B. Katok,
\href{https://www.mathnet.ru/eng/mmo237}{New examples in smooth ergodic
theory. Ergodic diffeomorphisms},
Trudy Moskov. Mat. Obshch. \textbf{23} (1970), 3--36 (Russian).

\bibitem{besicovitch}
A. Besicovitch,
\href{https://doi.org/10.4064/fm-28-1-61-65}{A problem on topological
transformation of the plane}, Fund. Math. \textbf{28} (1937), 61--65.

\bibitem{brouwer}
L.~E.~J. Brouwer,
\href{https://doi.org/10.1007/BF01456888}{Beweis des ebenen
Translationssatzes}, Math. Ann. \textbf{72} (1912), 37--54.

\bibitem{dowker}
Y.~N. Dowker,
\href{https://doi.org/10.2307/1969823}{The mean and transitive points
of homeomorphisms}, Ann. of Math. (2) \textbf{58} (1953), 123--133.

\bibitem{fh}
A. Fathi and M.~R. Herman,
\href{https://www.numdam.org/item/AST_1977__49__37_0/}{Existence de
difféomorphismes minimaux}, Astérisque \textbf{49} (1977), 37--59.

\bibitem{franks}
J. Franks,
\href{https://doi.org/10.1215/ijm/1255985102}{The Conley index and
non-existence of minimal homeomorphisms}, Illinois J. Math.
\textbf{43} (1999), 457--464.

\bibitem{gottschalk}
W.~H. Gottschalk,
\href{https://doi.org/10.1090/S0002-9904-1944-08262-1}{Orbit-closure
decompositions and almost periodic properties}, Bull. Amer. Math. Soc.
\textbf{50} (1944), 915--919.

\bibitem{hcr}
L. Hernández-Corbato, P. Le Calvez and F.~R. Ruiz del Portal,
\href{https://doi.org/10.2140/gt.2013.17.2977}{About the homological
discrete Conley index of isolated invariant acyclic continua},
Geom. Topol. \textbf{17} (2013), 2977--3026.

\bibitem{hk}
T. Homma and S. Kinoshita,
\href{https://doi.org/10.2969/jmsj/00530365}{On the regularity of
homeomorphisms of $E^n$}, J. Math. Soc. Japan \textbf{5} (1953), 365--371.

\bibitem{lcy}
P. Le Calvez and J.-C. Yoccoz,
\href{https://doi.org/10.2307/2952463}{Un théorème d'indice pour les
homéomorphismes du plan au voisinage d'un point fixe},
Ann. of Math. (2) \textbf{146} (1997), 241--293.

\bibitem{book}
R.~D. Mauldin (ed.),
\href{https://doi.org/10.1007/978-3-319-22897-6}{\emph{The Scottish
Book: Mathematics from the Scottish Café with Selected Problems from
The New Scottish Book}}, 2nd ed., Springer, 2015. Problem 115 by
S. Ulam, with commentaries by J.~C. Oxtoby and J. Franks, pp.~207--208.

\bibitem{pries}
C. Pries, \href{https://arxiv.org/abs/1605.08873v2}{A remark to the
theorem of Le Calvez and Yoccoz}, arXiv:1605.08873v2 (2019).

\bibitem{ulam}
S.~M. Ulam,
\href{https://www.osti.gov/servlets/purl/7218289\#page=39}{\emph{The Scottish Book}},
LA-6832, Los Alamos Scientific Laboratory, June 1977, Problem 115, p.~33.
\end{thebibliography}
\end{document}